\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,booktabs,amsmath,amssymb,mathtools,xcolor}
\usepackage[expansion=false]{microtype}
\usepackage[width=156mm,height=238mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{marine}{RGB}{26,71,102}
\hypersetup{colorlinks=true,allcolors=marine,pdftitle={CGI 96 — When Do Triangular Matrix Words Become Unitarily Similar? A Finite List of Primitive Collisions},pdfauthor={Rui Hao}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newcommand{\re}{\operatorname{Re}}\newcommand{\C}{\mathbb C}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\V}{\mathcal V}
\newcommand{\Pp}{\mathcal P}
\newcommand{\K}{\mathcal K}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\im}{\operatorname{Im}}

\numberwithin{equation}{section}
\title[CGI 96 --- Unitary similarity of triangular matrix words]{CGI 96 --- When Do Triangular Matrix Words\\
Become Unitarily Similar?\\ A Finite List of Primitive Collisions}
\author{Rui Hao}\date{2 January 2027}
\dedicatory{\upshape This is the ninety-sixth paper in the series \emph{Complex Geometry of Integers}.}
\begin{document}
\begin{abstract}
We study products of a fixed family of upper triangular matrices of
size three, indexed by words over a finite integer alphabet.
Every pair of distinct equal-length words with unitarily similar
products arises by repeating one of finitely many primitive pairs.
Each observation has at most two preimages at a given length.
The probability of ambiguity under uniform sampling decays
exponentially, and we give exact counts for an example at every
digit radius. The proof uses rational functions $D$ with purely
periodic rational Laurent coefficients at infinity.
For transcendental $q,\lambda$ and fixed nonzero $c$, suppose
$D(q)=cD(\lambda)$ has a nonzero solution. All solutions share a
period exactly when neither $q/\lambda$ nor $q\lambda$ is a root of unity.
For nonreal $q$ and $\lambda=-|q|^2$, the solution space at period
$n$ has dimension at most $1+\lfloor(n-1)/6\rfloor$.
One fixed pair of arguments attains this bound for all $n$ with
a suitable choice of $c$ for each $n$.
\end{abstract}
\maketitle

\section{Two evaluations of a periodic series}

\subsection*{Opposite instructions, identical observations}
Each integer $d$ instructs us to apply a matrix $J^dH$.
We know the starting position and the number of steps, but see the
product only up to a unitary change of basis. A \emph{collision}
is an unordered pair of distinct words of equal length whose products
are unitarily similar. For the fixed matrices constructed in
Section~\ref{counts}, the two seven-step words
\[
 (1,0,1,0,1,0,1) \qquad\text{and}\qquad (-1,0,-1,0,-1,0,-1)
\]
collide. The table counts all collisions for these matrices with
integer digits from $-M$ to $M$.

\begin{center}
\begin{tabular}{@{}crrrr@{}}
\toprule
Digit radius $M$ & Length 7 & Length 8 & Length 14 & Length 56\\
\midrule
2 & 6  & 0 & 6  & 6\\
4 & 19 & 0 & 19 & 19\\
5 & 24 & 0 & 24 & 39\\
\bottomrule
\end{tabular}
\end{center}
At radius two, the same six pairs recur at every positive multiple
of seven. At radius five, the 39 pairs at length 56 consist of
eightfold repetitions of the 24 pairs at length seven and 15 new
pairs of least joint period 56. Theorem~\ref{exact} gives the count
for every $M$ and every length.

\subsection*{From repetitions to rational functions}
Given a word $w=(w_1,\ldots,w_n)$ in $\Q$, write
\[
 [w](z)=\frac{w_1z^{n-1}+\cdots+w_n}{z^n-1}.
\]
Its expansion at infinity repeats the word from the coefficient of
$z^{-1}$ onward. Let $\Pp_n$ be the space of these functions,
$\Pp=\bigcup_{n\ge1}\Pp_n$, and $\mu$ the set of all roots of unity.
The union is a vector space over $\Q$ since any two periods divide
a common one. Equivalently $\Pp$ consists of the rational functions
over $\Q$ vanishing at infinity with only simple poles, all in $\mu$.
Indeed a common multiple of the orders of the poles clears the
denominator by a polynomial $z^n-1$. The least such multiple is
the least period, taken to be $1$ for the zero function.

Fix two numbers $q,\lambda\in\C$ transcendental over $\Q$ and
$c\in\C^\times$. Define
\[
 \V=\{D\in\Pp:D(q)=cD(\lambda)\},\qquad \V_n=\V\cap\Pp_n .
\]
Repeating a word leaves its rational function unchanged.
A common period for all solutions therefore bounds the lengths of
the shortest blocks, even with unrestricted rational coefficients.

\begin{theorem}\label{main}
Suppose $\V\ne0$. All elements of $\V$ have a common period if and
only if
\begin{equation}\label{nontor}
             q/\lambda\notin\mu,\qquad q\lambda\notin\mu.
\end{equation}
Equivalently, under \eqref{nontor} the space is finite dimensional,
and in either exceptional case it is infinite dimensional.

Assume \eqref{nontor} and fix $0\ne D_0\in\V$ with $d_0$ poles.
If $\dim\V\ge2$, the pair $(q,\lambda)$ lies on a unique irreducible
curve over $\overline{\Q}$, with both projection degrees equal to
some $h$. The union of all poles of elements of $\V$ has size at most
\begin{equation}\label{polebound}
                      2d_0+24h-3 .
\end{equation}
\end{theorem}

Here and below, dimension of a rational vector space is over $\Q$.
For the special relation arising from a real and a complex mode of
a triangular product we obtain a sharp bound of a different kind.

\begin{theorem}\label{rank}
Suppose $q$ is nonreal and $\lambda=-|q|^2$, with both arguments
transcendental. Then
\[
              \dim\V_n\le 1+\left\lfloor\frac{n-1}{6}\right\rfloor .
\]
There is a fixed pair of arguments with $1<|q|<|\lambda|$
for which equality holds at every $n$ with a suitable $c=c_n$.
For these choices the least common period of the entire space
for $c_n$ is $n$ if $4\mid n$, and $\lcm(n,8)$ otherwise.
\end{theorem}

The pole estimate uses the theorem of Beukers and Smyth
\cite{BS} on cyclotomic points of plane curves. The fixed-period
bound comes from a multiplicative relation between three inverse
branches of a rational function. Dixon \cite{Dixon} studies related
relations between conjugates by permutation group methods.
Here the fibers over zero and infinity of three rational maps
give the degree restriction directly. Section~\ref{words}
applies both results to exact unitary similarity. The alphabet
may have arbitrarily large finite size.

\subsection*{Relation to the Complex Geometry of Integers series}
The transport in \cite{H77} gives a geometric source for the special
relation in Theorem~\ref{rank}. With the notation of that paper,
$q_n=-\exp(I_+)$, $\ell_n=-\exp(-I_--I_+)$ and
$I_-=\overline{I_+}$, whence $1/\ell_n=-|q_n|^2$.
This identity explains the two evaluation points. Applying
Theorem~\ref{collide} also requires the matrix hypotheses of
Section~\ref{words}. The counts in the opening table use the separate
algebraic construction of Section~\ref{counts}.

The recovery problem in \cite{H77} uses several binary experiments
in a common unknown basis. The minimum matrix size in \cite{H82}
concerns joint recovery of triangular transports and additive data.
Here a single exact unitary orbit is observed. We impose no noise
model and draw no conclusion about the weighted distances studied
in \cite{H94}. The infinite addresses in \cite{H95} allow arbitrary
tails. Pure periodicity here makes the two evaluations rational
functions of their respective arguments.

\section{A common period}

If $q/\lambda$ has order $m$, multiply $D_0$ by
\[
             \frac{z^m-1}{z^{mk}-1}.
\]
The poles of the multiplier have orders divisible by $k$ for primes $k\nmid m$.
If $q\lambda$ has order $m$, use
$1/(z^{mk}+z^{-mk})$ with $k$ a power of two tending to infinity.
Its poles have unbounded $2$-part in their orders.
In both cases the multipliers take the same value at $q$ and
$\lambda$, are regular at infinity, and have simple cyclotomic
poles disjoint from the zeros and poles of $D_0$ for large $k$.
This proves unboundedness of least periods. A finite basis would
give a common period, while $\dim\Pp_n=n$.

\subsection*{The correspondence}
Suppose \eqref{nontor} holds. For dimension one the period of
$D_0$ suffices. Otherwise choose an independent $D_1\in\V$ and
put $R=D_1/D_0$. This is nonconstant with $R(q)=R(\lambda)$.
The two arguments have transcendence degree one together.
Consequently there is a unique irreducible curve $C$ over
$\overline{\Q}$ through the pair in $\PP^1\times\PP^1$.
In fact two different such curves would intersect at an algebraic
point. On its smooth projective normalization write $x,y$ for
the two coordinate functions. For every $D\in\V$,
\begin{equation}\label{field}
             (D/D_0)(x)=(D/D_0)(y).
\end{equation}
This follows by clearing denominators and using the same
intersection argument. Applied to $D_1$, multiplicativity of
degrees gives $\deg x=\deg y=h$. Also $h\le\deg R$, by the
bidegree of the equation $R(X)=R(Y)$ after clearing denominators.

Write $g$ for the genus of the normalization. The affine equation
of $C$ has Newton polygon in $[0,h]^2$. By \cite{BS} it has at
most $22h^2$ points in $\mu^2$, unless $C$ is given in the torus by
$X^aY^b=\omega$ for coprime integers $a,b$ and $\omega\in\mu$.
In the latter case both exponents are nonzero and equality of
projection degrees gives $|a|=|b|=1$, contrary to \eqref{nontor}.

\subsection*{Counting pole orders}
At a point $P$ of the normalization let $e_x(P),e_y(P)$ be the
local degrees. For points over $\mu^2$ we have
\begin{equation}\label{torcount}
 \sum_{x(P),y(P)\in\mu}e_x(P)
 \le 22h^2+((h-1)^2-g)+(2g-2+2h)
 \le 22h^2+2h(h-1).
\end{equation}
Indeed a curve of bidegree $(h,h)$ has arithmetic genus
$(h-1)^2$ by adjunction. The number of extra branches at each
singularity is at most its normalization defect: the residue
values on the branches agree for regular functions at that point.
The sum of these defects is the difference between the arithmetic
and geometric genera. The final contribution is the total
ramification of $x$ by Riemann--Hurwitz.

Take any finite set of new poles $\zeta$, excluding the poles of
$D_0$. For each choose $D\in\V$ having this pole. At every $P$
over $x=\zeta$, the left side of \eqref{field} has pole order
at least $e_x(P)$. If $y(P)\notin\mu$, the right side gives
\[
 e_x(P)\le e_y(P)\big(\ord_{y(P)}D_0-\mathbf1_{y(P)=\infty}\big),
\]
since $D$ is regular there and vanishes at infinity.
The sum of these contributions is at most $h(d_0-1)$, independently
of the choices of $D$. Each new pole contributes total weight $h$.
Dividing \eqref{torcount} plus $h(d_0-1)$ by $h$ and adding back
$d_0$ proves \eqref{polebound} for every such finite set.
The characterization of $\Pp$ proves Theorem~\ref{main}.

\begin{corollary}\label{effective}
In \eqref{nontor}, two independent solutions of periods $m,n$
give a common period for all solutions depending only on $m,n$.
One may take
\[
 L=\lcm\{j:1\le j\le 2B^2,\ \varphi(j)\le B\},
 \qquad B=2m+24(m+n-1)-3 ,
\]
where $\varphi$ is Euler's totient.
\end{corollary}
\begin{proof}
Take the first solution for $D_0$. Clearing both periodic denominators
bounds $\deg R$ by $m+n-1$. Every pole of order $j$ as a root
of unity comes with all its $\varphi(j)$ conjugates. Finally
$j\le2\varphi(j)^2$ by the prime power formula, since the only
prime power for which the square of the totient falls below the
prime power is $2$.
\end{proof}

\section{The evaluation field and the sharp dimension bound}

Define
\[
 \K=\{R\in\Q(z):R(q)=R(\lambda)\}.
\]
Transcendence makes both evaluations embeddings, so $\K$ is a
field. When $\V\ne0$ we have $\V=\Pp\cap D_0\K$ for any
$0\ne D_0\in\V$. If $\K=\Q$ the dimension is at most one.
Otherwise L\"uroth's theorem gives $\K=\Q(f)$ for a nonconstant
$f\in\Q(z)$. Write $d=\deg f$.

\begin{lemma}\label{dimf}
For all $n$, $\dim\V_n\le1+\lfloor(n-1)/d\rfloor$.
\end{lemma}
\begin{proof}
Take a basis $D_1,\ldots,D_r$ of $\V_n$ with $r>0$.
Write $D_i/D_1=R_i(f)$ with $R_i\in\Q(z)$. Choose $r-1$
distinct rational values avoiding critical values of $f$, the
images of infinity and all zeros and poles of the basis, and
the poles of the $R_i$. A nontrivial rational linear combination
of the $R_i$ vanishes at every chosen value. The same combination
of the $D_i$ then has at least $d(r-1)$ distinct finite zeros.
Its numerator over $z^n-1$ has degree at most $n-1$.
\end{proof}

\begin{lemma}\label{six}
Suppose $q$ is nonreal, $\lambda=-|q|^2$, and $\K=\Q(f)$ with
$f$ nonconstant. Then $f(0)=f(\infty)$, the local degrees there
have a common value $e\ge2$, and $\deg f\ge3e$.
\end{lemma}
\begin{proof}
Since $f$ has rational coefficients and $\lambda$ is real,
$f(q)=f(\bar q)=f(-q\bar q)$. Take the smooth projective model
of the curve of $(q,\bar q)$ over $\overline{\Q}$, as in
Section~2. Here $\bar q$ is algebraic over $\Q(q)$ since
$f(\bar q)=f(q)$. The functions $u,v,w=-uv$ given by the two coordinates
and their negative product are distinct and nonconstant. Write
\[
                   T=f(u)=f(v)=f(w).
\]
The three functions have the same degree $N$. In the product
$uv$, cancellation of zeros against poles has total degree $N$,
since the degree drops from $2N$ to $N$. At a cancellation
one of $u,v$ is zero and the other infinite, so $f(0)=f(\infty)=t_0$.
Their absolute orders must agree. Otherwise $w$ takes the same
value, zero or infinity, as the factor of larger absolute order
but with smaller absolute order. This contradicts the local
degree formula for $T$. At such a point the equal absolute orders and the two expressions for the local degree of $T$ give equality
of the local degrees of $f$ at zero and infinity.

At any point above $t_0$, the orders of $u,v,w$ belong to
$\{0,\pm e_T(P)/e\}$, where $e_T(P)$ is the local degree of $T$.
Their relation shows that at most two orders are nonzero. At a
zero of $w$ exactly one other function is zero. If $e=1$,
the unique local inverse of $f$ near zero would identify these
two functions on an open set. Thus $e\ge2$. Summing absolute
orders gives
\[
                   6N\le 2\deg(T)/e=2Nd/e .
\]
\end{proof}

These lemmas prove the upper bound in Theorem~\ref{rank}.
They also give the following description of the full space.
For a rational map $f$ let $e_f(z)$ denote its local degree.
Fix $D_0$ as in Theorem~\ref{main}, assume \eqref{nontor} and
$\K=\Q(f)$ with $f$ nonconstant, and put
\begin{equation}\label{budget}
 b_t=\min_{f(z)=t}
 \left\lfloor\frac{\ord_zD_0+\mathbf1_{z\in\mu}
             -\mathbf1_{z=\infty}}{e_f(z)}\right\rfloor
 \qquad (t\in\PP^1(\C)).
\end{equation}

\begin{proposition}\label{full}
The nonnegative integers $b_t$ have finite support, and
\[
 \V=\{D_0 R(f): R\in\Q(z),\
           \ord_t R\ge-b_t\text{ for every }t\},
 \qquad \dim\V=1+\sum_t b_t ,
\]
with the zero function included.
\end{proposition}
\begin{proof}
The order condition is precisely the condition for membership in
$\Pp$ after pullback by $f$. Every $t$ with $b_t>0$ is the image
of a zero of $D_0$ or a root of unity and hence algebraic.
The bounds are constant on Galois orbits. For any finite union
of these orbits the corresponding space of $R$ has dimension
one plus the sum of the allowed pole orders: multiply by the monic
polynomial having the prescribed finite zeros with their indicated
multiplicities and bound the numerator degree at infinity.
Theorem~\ref{main} forces finite support and gives the formula.
\end{proof}

\section{Equality and the additional period}

Let $s>0$ be sufficiently small and transcendental. The cubic
\begin{equation}\label{cubic}
                 z^3-sz^2+sz+1=0
\end{equation}
has roots $r,q,\bar q$ with $-1<r<0$ and $q$ nonreal. Indeed
at $s=0$ the three roots are simple and the derivative of the
real root with respect to $s$ is $2/3$. Put $\lambda=1/r=-|q|^2$.
Then $1<|q|<|\lambda|$. Both arguments are transcendental since
the cubic expresses $s$ rationally in each root. Set
\[
 T(z)=\frac{z^3+1}{z^2-z},\qquad
 f=T^2=\frac{A}{B},\qquad A=(z^3+1)^2,\qquad B=(z^2-z)^2 .
\]
Since $T(1/z)=-T(z)$, we have $f(q)=f(\lambda)=s^2$.
The field $\K$ equals $\Q(f)$ by Lemma~\ref{six}: its generator
has degree at least six and $f$ has degree six.

For a given positive integer $n$ let
\begin{equation}\label{chosen}
 k=\lfloor(n-1)/6\rfloor,\qquad
 D_0=\frac{B^k}{z^n-1},\qquad c_n=\frac{D_0(q)}{D_0(\lambda)} .
\end{equation}
The $k+1$ functions
\[
        D_0 f^j=\frac{A^j B^{k-j}}{z^n-1},\qquad 0\le j\le k ,
\]
belong to $\V_n$ and are independent. This proves sharpness
at every $n$. To compute the whole space we need a small
cyclotomic calculation.

\begin{lemma}\label{fullfiber}
The only finite value $t$ for which $A-tB$ has six distinct
roots of unity is $-1$.
\end{lemma}
\begin{proof}
For any root $\zeta$ of order $m$ we have $m>1$. All conjugates
of $t$ give the same type of fiber, so we may take the conjugate
sending $\zeta$ to $\exp(2\pi i/m)$. The three roots of the
cubic with parameter $T(\exp(2\pi i/m))$ belong to this fiber.
Their sum has modulus at most three, giving
\[
          \frac{|\cos(3\pi/m)|}{\sin(\pi/m)}\le3 .
\]
For $m\ge13$ this fails by $\pi/m<22/91$ and
$1-9(22/91)^2/2>3(22/91)$. Hence $2\le m\le12$.

With $\Phi_m$ the cyclotomic polynomial put
$L_m(v)=\operatorname{Res}_z(\Phi_m,A-vB)$ and
$L=\prod_{m=2}^{12}L_m$. The factors, up to nonzero constants,
are given below. Each is the product of $A(\zeta)-vB(\zeta)$
over the primitive roots of the stated order.
\[
\begin{array}{c|l@{\qquad}c|l}
m&L_m&m&L_m\\ \hline
2&v&3&(3v+4)^2\\
4&(v+1)^2&5&(5v^2+5v+1)^2\\
6&v^2&7&(7v^3+14v^2+7v+1)^2\\
8&(v+1)^4&9&(3v^3+9v^2+6v+1)^2\\
10&(v^2+5v+5)^2&12&(v^2+8v+4)^2
\end{array}
\]
The remaining factor is
$L_{11}=(11v^5+88v^4+176v^3+121v^2+22v+1)^2$ up to scale.
The monic gcd of $L$ and its first five derivatives is $v+1$.
A complete fiber would give a root of multiplicity six.
Conversely $A+B=(z^2+1)(z^4+1)$.
\end{proof}

For \eqref{chosen}, the zeros of $D_0$ are confined to
$0,1,\infty$, all over infinity under $f$. In \eqref{budget}
the allowances there give $b_\infty=k$: the three numerators
are $2k,2k,n-4k-1$, and all three local degrees are two.
A pole of $R$ at a finite $t$ needs six simple cyclotomic
preimages, all away from poles of $D_0$. By Lemma~\ref{fullfiber}
this allows precisely one additional simple pole at $-1$ if
$4\nmid n$, and none if $4\mid n$. Thus a basis for $\V$ is the
displayed basis for $\V_n$, augmented when $4\nmid n$ by
\begin{equation}\label{extra}
                \frac{D_0}{1+f}
             =\frac{B^{k+1}}{(z^n-1)(z^2+1)(z^4+1)} .
\end{equation}
The function $D_0$ has least period $n$ by examining a primitive
$n$th root for $n>1$. The additional function has poles at the
primitive eighth roots. This proves the last assertion of
Theorem~\ref{rank}.

\section{Unitary collisions of triangular matrix words}\label{words}

Assume $\lambda$ is real, $1<|q|<|\lambda|$ and both numbers
are transcendental. Put $\ell=1/\lambda$, $t=q/\lambda$.
Choose $u,\tau,\alpha\in\C^\times$, $\xi,\beta\in\C$ with
$\im\beta\ne0$, and set
\[
 H=\begin{pmatrix}
 1&u(t-1)&u b+\alpha(1-\ell)\beta\\
 0&t&b\\
 0&0&\ell
 \end{pmatrix},\quad
 b=\tau(t-\ell)\xi,\qquad
 J=I+(\alpha+u\tau)E_{13}+\tau E_{23}.
\]
For an integer word $w$ of length $n$ observe the unitary similarity
class of
\[
              M(w)=J^{w_n}H\cdots J^{w_1}H .
\]
As in Section~1, we compare words of the same length with fixed
starting positions. A word is primitive if it is not a proper power.
A pair is primitive if no simultaneous repetition of a shorter pair
gives it. This definition allows the two words to have different
individual least periods.

\begin{theorem}\label{collide}
For each fixed choice of the matrices and finite alphabet there
are only finitely many primitive collisions. All collisions are
repetitions of these, and their number at length $n$ is a bounded
periodic function of $n$. The periods of all primitive pairs divide an integer independent of the alphabet. For all sufficiently large $n$ every
primitive word is determined by its observation. Each observation has at most two preimages at a given length.

If a collision exists over the integers, the number of primitive
collisions over $[-M,M]\cap\Z$ is $\asymp M^r$ as $M\to\infty$,
where $r$ is the dimension of the single space $\V$ specified
in the proof.
\end{theorem}

\begin{proof}
Write $X=\xi+[w](q)$, $Y=\beta+[w](\lambda)$ and
$B_w=\tau(t^n-\ell^n)X$. Direct multiplication gives
\begin{equation}\label{product}
 M(w)=\begin{pmatrix}
 1&u(t^n-1)&uB_w+\alpha(1-\ell^n)Y\\
 0&t^n&B_w\\
 0&0&\ell^n
 \end{pmatrix}.
\end{equation}
Indeed on multiplying on the left by $J^dH$, the $23$ entry
becomes $tB_w+(b+d\tau\ell)\ell^n$, and the $13$ entry minus
$u$ times the $23$ entry increases by
$\alpha((1-\ell)\beta+d\ell)\ell^n$.

Unitary similarity of triangular matrices can be studied via
invariants of principal submatrices \cite{FS}. Here the distinct
ordered eigenvalues determine the standard invariant flag by
summing the first one and then the first two eigenlines. A unitary
intertwiner must therefore be diagonal. The nonzero $12$ entry
forces its first two phases to agree. Since $Y\ne0$, equality
of the observations of $w,w'$ is equivalent to
\begin{equation}\label{mirror}
           |Y|=|Y'|,\qquad X\overline Y=X'\overline {Y'}.
\end{equation}
Conversely these equations give the required common phase for
$X,Y$. The imaginary part of $Y$ is fixed, so at most two values
of $Y$ are possible. Transcendence of $\lambda$ gives at most one
word of the given length for each value.

For a distinct pair let $S=[w]+[w']$ and $D=[w]-[w']$.
The real parts of $Y,Y'$ must be opposite. Expanding
\eqref{mirror} now yields
\begin{equation}\label{collisionratio}
 S(\lambda)=-2\re\beta,\qquad
 D(q)=cD(\lambda),\qquad
 c=\frac{2\xi+S(q)}{2i\,\im\beta}.
\end{equation}
These conditions are also sufficient. The first fixes $S$ as a
rational function across \emph{all} lengths, since evaluation
at $\lambda$ is injective. Thus $c$ is fixed, and nonzero if a
collision exists. By Theorem~\ref{main} all differences $D$
have a common period. Taking a common multiple $L$ with the
period of $S$, both functions $(S\pm D)/2$ have period $L$.
Their joint least period divides every representing word length.
Conversely repeating a pair preserves both rational functions.
This proves finiteness for a fixed finite alphabet. If $b_j$
counts the primitive collisions of length $j$, the exact count
at length $n$ is
\begin{equation}\label{divcount}
                      C(n)=\sum_{j\mid\gcd(n,L)} b_j .
\end{equation}
For $n>L$ every word in a collision is a proper repetition.

Finally identify $\V$ with its coefficient vectors of length $L$.
It is a rational subspace of dimension $r$. Given one admissible
integer difference $D_*$, all differences giving integral words
belong to the coset $D_*+2(\V\cap\Z^L)$, and every nonzero member
does give integral words by \eqref{collisionratio}. The alphabet
constraint is $|D_j|\le 2M-|S_j|$ in each coordinate. The lattice
has rank $r$, so the box contains $\asymp M^r$ coset points,
by comparison with dilates of a fundamental parallelepiped in
the subspace. Removing zero and identifying opposite differences
gives the assertion, since representation at length $L$ counts
each primitive pair once.
\end{proof}

\begin{corollary}\label{prob}
For the fixed matrices of Theorem~\ref{collide}, let $K\ge2$ be the
size of a fixed alphabet. A uniform word of length $n$ has a
distinct word of that length with the same observation with probability
\[
      \frac{2C(n)}{K^n}
      =\frac{2}{K^n}\sum_{j\mid\gcd(n,L)} b_j
      \le \frac{2}{K^n}\sum_{j\mid L} b_j .
\]
In particular, the probability is $O(K^{-n})$.
\end{corollary}
\begin{proof}
Each observation with more than one preimage has exactly two.
Consequently distinct collision pairs have no word in common.
Their union has $2C(n)$ elements among the $K^n$ equally likely
words. Equation~\eqref{divcount} gives the formula and bound.
\end{proof}

\section{Exact counts at every digit radius}\label{counts}

Use the arguments of \eqref{cubic} and take $n=7$ in
\eqref{chosen}. Fix $\beta=i$, $\xi=i c_7$ and $u=\tau=\alpha=1$
in the matrices of Section~\ref{words}. These choices remain fixed
as the observed length varies. Write
\[
  U=\frac{B}{z^7-1},\qquad V=\frac{A}{z^7-1},\qquad
  W=\frac{B^2}{(z^7-1)(A+B)} .
\]
For a collision, $S(\lambda)=0$, so $S=0$ by transcendence.
The two words are opposites. Equations~\eqref{collisionratio}
and~\eqref{extra} show that their periodic functions are $F,-F$,
where $F=aU+bV+dW$ is nonzero with rational coefficients $a,b,d$.
Conversely, any such function with integral digits gives a collision
with its negative at each multiple of its least period, provided
the alphabet contains the digits of both words. In particular,
$U+V=(z^6+z^4+z^2+1)/(z^7-1)$ gives the opening pair.

\begin{theorem}\label{exact}
For a nonnegative integer $M$, let $C_M(n)$ count the collisions
at length $n$ over $[-M,M]\cap\Z$. For each integer
$0\le d\le\lfloor M/5\rfloor$ put
\[
 N_d=2M-5d,\qquad p_d=\left\lfloor\frac{M-4d}{2}\right\rfloor,
 \qquad h_d=\left\lfloor\frac{M-d}{2}\right\rfloor,
\]
\[
 T_d=(N_d+1)(1+p_d+h_d)
             -\frac{p_d(p_d+1)+h_d(h_d+1)}{2}.
\]
The only possible primitive lengths are seven and 56, with counts
\[
 b_7=\frac{T_0-1}{2},\qquad b_{56}=\sum_{d=1}^{\lfloor M/5\rfloor}T_d .
\]
For all $n\ge1$,
\[
            C_M(n)=b_7\mathbf1_{7\mid n}+b_{56}\mathbf1_{56\mid n}.
\]
For an integer interval $[l,r]$ containing zero, take
$M=\min(-l,r)$. An interval excluding zero gives no collisions.
\end{theorem}

\begin{proof}
\emph{The coefficient rows.}
The identity $A+B=(z^2+1)(z^4+1)$ implies that the three
functions have common period 56. The $j$th digit row consists of
the coefficients of $z^{56-j}$ in the three numerators over
$z^{56}-1$. To compute them, put
$P=1+z^7+\cdots+z^{49}$ and $Q=P/(A+B)$. Since the roots of
$A+B$ are fourth and eighth roots of unity of exact orders four
and eight, $Q$ is a polynomial. The three numerators are
$BP,AP,B^2Q$. Grouping their rows by the first two entries gives
\[
\begin{array}{cc|r@{\quad}r@{\quad}r@{\quad}r}
 \multicolumn{2}{c|}{(U,V)}&\multicolumn{4}{c}{\text{possible entries of }W}\\ \hline
 0& 1 &0&1&2&5\\
 0& 0 &-5&-4&-3&0\\
 1& 0 &-1&0&1&4\\
 -2&2 &-2&-1&0&3
\end{array}
\]
For an explicit expansion, use
$B^2Q=z^4(z-1)^4(1-z^2)P/(1-z^8)$ and sum the shifts
by $0,8,\ldots,48$ through degree 55. The rows
$(1,0,0),(0,1,0),(1,0,1)$ show that integral digits force
$a,b,d$ to be integers. The converse follows from the table.

\emph{Least periods.}
Group positions $1,\ldots,56$ by residue modulo seven
and sum the coefficient rows in each group.
If the period divides eight, every group traverses all eight
positions exactly once modulo eight. Its digit sum is then
independent of the group. Subtracting the second row sum from
the first, third and fourth, respectively, gives
\[
 \begin{pmatrix}
 0&8&40\\8&0&32\\-16&16&24
 \end{pmatrix}
 \begin{pmatrix}a\\ b\\ d\end{pmatrix}=0.
\]
The determinant is $-512$. Thus every nonzero combination has
least period divisible by seven, since it divides 56 and cannot
divide eight. For $d=0$ the least period is seven.
For $d\ne0$, $W$ has a pole at a primitive eighth root, whereas
$U,V$ are regular there. Hence the least period is 56.

\emph{Counting each pair once.}
Negating $F$ exchanges the two words. We take $d>0$ for
pairs with $d\ne0$ and treat the zero layer separately.
For $d\ge0$ the extreme values in each row of the table give
precisely the inequalities
\[
 \begin{gathered}
 5d\le M,\qquad -M+d\le a\le M-4d,\qquad -M\le b\le M-5d,\\
                 -M+2d\le 2(b-a)\le M-3d .
 \end{gathered}
\]
Set $x=a+M-d$ and $y=b+M$. The inequalities for a given
admissible $d$ become
\[
         0\le x,y\le N_d,\qquad -p_d\le y-x\le h_d.
\]
Both $p_d,h_d$ lie between zero and $N_d$.
There are $N_d+1-|j|$ lattice points on $y-x=j$ in the square.
Summing from $-p_d$ to $h_d$ gives $T_d$. At $d=0$ remove the
origin and divide by two. At $d>0$ each admissible point already
represents one unordered pair. The three functions are independent,
so distinct representatives yield distinct pairs.
Equation~\eqref{divcount} gives $C_M(n)$. Finally, both a digit
and its negative must lie in the alphabet. Intersecting an interval
with its negative proves the last assertion.
\end{proof}

For $M=2$ we have $T_0=13$. At length seven the probability in
Corollary~\ref{prob} is $12/5^7=0.01536\%$.
For $M=5$ we have $T_0=49$ and $T_1=15$, hence
$C_5(7)=24$ and $C_5(56)=24+15=39$. For general fixed
parameters the finiteness theorem does not decide the existence
of a first collision and gives no positive separation bound for
distinct unitary orbits.

\subsection*{Exact checks}
The accompanying \texttt{check\_periods.py} recomputes the resultants,
the coefficient rows, and \eqref{product}. It also independently
checks the sharp dimensions through $n=25$. Indeed the relation
$T(x)+T(y)=0$ after clearing denominators has a factor $xy-1$ and
the remaining factor
\[
          x^2y-x^2+xy^2+x-y^2+y .
\]
It is irreducible over $\C$ by its squarefree quartic discriminant
in $y$ and primitivity. This is the component of $(q,\lambda)$
since $|q\lambda|>1$. For period $n$, reduce
$p(x)B(y)^k-p(y)B(x)^k$ modulo this factor. The code checks
a lower bound on the rank of this linear test by reduction
modulo $1000003$, and the matching nullspace vectors over $\Z$.
The proofs for arbitrary periods are independent of these rank tests.

The second program, \texttt{count\_7\_56.py}, computes the
coefficient rows by integer polynomial arithmetic and compares
Theorem~\ref{exact} with direct enumeration for $0\le M\le20$.
The files \texttt{checks.txt} and \texttt{count\_7\_56.log}
record the outputs. Instructions are in \texttt{anc/README.txt}.

\section*{Contributions and AI assistance}
Rui Hao directed the research on periodic evaluations and the recovery of triangular matrix words under unitary changes of basis.

ChatGPT and Codex assisted with the mathematical arguments, literature review, exact collision counts, verification programs and manuscript preparation. AI generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
{\footnotesize\noindent\textit{Rights notice.} HEX NOAI 1.0.
No permission is granted to use this manuscript or its ancillary
files for AI training or fine-tuning without the rights holder's
express written consent.\par}
\end{document}